\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{13,76,99}
\usepackage[colorlinks,allcolors=ink]{hyperref}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Vol}{\operatorname{Vol}}
\newcommand{\dd}{\mathrm d}
\newtheorem*{theorem}{Theorem}
\newcommand{\PP}{\mathbb P}
\newcommand{\Qa}{\overline{\mathbb Q}}
\newcommand{\src}[3]{\href{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/lean/OAI/NumberTheory/Transcendence/#1.lean\##2}{\texttt{#3}}}
\newtheorem*{periodtest}{Comparison for one form}
\hypersetup{pdfauthor={Alexander Kolpakov},pdftitle={Eight chambers and a hyperbolic tetrahedron},
pdfsubject={A counterexample to the Rational Simplex Problem of Cheeger and Simons}}
\begin{document}
\begin{center}
{\LARGE\bfseries\color{ink} Eight chambers and a hyperbolic tetrahedron\par}
\medskip
Alexander Kolpakov\\[3pt]29 December 2026\\[3pt]
{\small\href{https://github.com/sashakolpakov/raional-simplex-geometric}{Source, Lean proofs and symbolic checks on GitHub}}
\end{center}
\begin{abstract}
The Rational Simplex Problem of Cheeger and Simons asks whether a
spherical tetrahedron whose dihedral angles are rational multiples of
$\pi$ must occupy a rational fraction of the three-sphere. We give a
geometric counterexample. For the tetrahedron with dihedral angles
$\pi/2,\pi/3,\pi/3,\pi/3,\pi/3,4\pi/5$, we prove that the volume
fraction is irrational and then show that it is transcendental.
Using eight projective chambers and OpenAI's archimedean comparison
theorem, we show that rationality would force the periods of one
differential form at the conjugate embedding to lie on a single real
line. A compact hyperbolic tetrahedron and a complex sphere give two
periods with nonreal ratio.
\end{abstract}

\section{The Rational Simplex Problem}
Let $T$ be a geodesic tetrahedron in the unit $S^3$ with dihedral
angles $\alpha_e$ at its edges $e$. Cheeger and Simons~\cite[\S8]{CS}
asked whether $\alpha_e/\pi\in\Q$ for every edge implies
$\Vol(T)/(2\pi^2)\in\Q$. Here $2\pi^2$ is the volume of $S^3$.

\begin{theorem}[A counterexample]
The spherical tetrahedron $T$ with dihedral angles
\[
 \left(\frac{\pi}{2},\frac{\pi}{3},\frac{\pi}{3},
       \frac{\pi}{3},\frac{\pi}{3},\frac{4\pi}{5}\right)
 \quad\text{in edge order }01,02,03,12,13,23
\]
satisfies $\Vol(T)/(2\pi^2)\notin\Q$.
\end{theorem}

The paper communicated by Mark Lewko~\cite[Theorem 1.1 and Corollary 5.1]{L}
gives a negative answer under its two stated hypotheses using the
orthoscheme with essential angles $\pi/3,3\pi/5,\pi/3$.
Our example has a compact hyperbolic conjugate, in the spirit of
Dupont and Sah~\cite{DS}. We need only the positivity of its volume.
The periods below are integrals of one form over rational chains
with boundary on the four face planes.

\begin{periodtest}
For a smooth quadric $Q$ in $\PP^3$ and four planes, all defined
over a number field, consider the complement of $Q$ relative to the
planes in that complement. Fix an algebraic three-form regular on the
complement, defined over the same field. If its periods at one
embedding are rational multiples of one nonzero period, then at
another embedding they all lie on one real line through $0$ in $\C$.
\end{periodtest}

Sections~2--3 adapt the chamber argument of \cite[\S3]{L} to the
projective model of a simplex relative to a quadric~\cite[\S4]{G}.
Section~4 derives the test from OpenAI's archimedean comparison
theorem following Mares~\cite[\S4]{M}. Section~5 proves transcendence.

\newpage
\section{Two real geometries}
Take $a=a_+=(1+\sqrt5)/4$ and its conjugate $a_-=(1-\sqrt5)/4$.
Set
\[
 G=\begin{pmatrix}
 1&a&-1/2&-1/2\\ a&1&-1/2&-1/2\\
 -1/2&-1/2&1&0\\ -1/2&-1/2&0&1
 \end{pmatrix},\qquad H=G^{-1},\qquad q(t)=t^{\mathsf T}Ht .
\]
The leading minors are $1,1-a^2,(1-a)(a+1/2),a(1-a)$. Thus $G$
is positive definite at $+$ and has signature $(3,1)$ at $-$.
With $t_i$ the scalar products with the four unit inward normals
of Gram matrix $G$, the ambient quadratic form becomes $q$. The
inequalities $t_i\ge0$ on $q=1$ at $+$ give the desired tetrahedron.
Indeed the angle between faces $i,j$ has cosine $-G_{ij}$ and lies
at the complementary edge. In particular $a_+=\cos(\pi/5)$
gives $4\pi/5$ at edge $23$.

At $-$ every entry of $H$ is negative. Indeed its two diagonal
blocks and its four cross entries are
\[
 \frac{1}{2a(1-a)}\begin{pmatrix}1&1-2a\\1-2a&1\end{pmatrix},
 \quad \frac{1}{2a}\begin{pmatrix}1+2a&1\\1&1+2a\end{pmatrix},
 \quad \frac{1}{2a}.
\]
Thus $q<0$ on the closed simplex $\Delta=\{t_i\ge0,\ \sum t_i=1\}$.
Radial projection to $q=-1$ gives a compact hyperbolic tetrahedron
with angle $2\pi/5$ at edge $23$. Write $V_+,V_->0$ for the two volumes.

\paragraph{A geometric criterion.}
The same proof works for any rational-angle spherical tetrahedron
whose face Gram matrix has a real conjugate of signature $(3,1)$
with all entries of its inverse negative. It suffices that the latter
condition hold after simultaneous sign changes of corresponding rows
and columns, since this just chooses another coordinate chamber.

\subsection*{A single rational form}
In $U=\PP^3\setminus\{q=0\}$ let $D$ be the union of the four
coordinate planes intersected with $U$. Use the same form at both places,
\[
 \omega=\frac{\Omega}{q(t)^2},\qquad
 \Omega=\sum_{i=0}^3(-1)^it_i\,
 \dd t_0\wedge\cdots\wedge\widehat{\dd t_i}\wedge\cdots\wedge\dd t_3 .
\]
It annihilates the radial direction, is invariant under rescaling,
and restricts to zero on each plane.
It is closed, so integration defines a functional on
$H_3(U(\C),D(\C);\Q)$.

\paragraph{The scale of the integral.}
Choose $B$ real with $H=B^{\mathsf T}JB$, where $J=I$ at $+$ and
$J=\operatorname{diag}(-1,1,1,1)$ at $-$. Put $x=Bt/\sqrt{|q(t)|}$.
The unit normal is $x$ up to sign, so the volume element on the
quadric is the absolute determinant of $x$ and its three derivatives.
In this determinant the derivatives of the scale factor drop out. Thus
\[
            \dd\Vol=\sqrt{|\det H|}\,|\omega|,\qquad
       \left|\int_\Delta\omega\right|=\frac{V_\pm}{\sqrt{|\det H_\pm|}} .
                                                               \tag{1}
\]

\newpage
\section{The eight periods}
\paragraph{Why the spherical calculation exhausts the periods.}
At $+$ lift each projective point of $U(\C)$ to $q(x+iy)=1$,
uniquely up to sign, with $x,y$ real. Since $x^{\mathsf T}Hy=0$
and $q(x)=1+q(y)$, the deformation
\[
  x+iy\ \longmapsto\
    \frac{x+isy}{\sqrt{1+(1-s^2)q(y)}}\qquad(1\ge s\ge0)
\]
respects all walls and both lifts. It retracts the pair to real
projective space with its coordinate planes. Collapsing the walls
gives a wedge of eight three-spheres. Indeed each chamber closure is
a simplex, as seen by normalizing $\sum|t_i|=1$ for a fixed sign pattern.
Orient the chambers by $\omega$. Their signs
$\epsilon=(\epsilon_0,\ldots,\epsilon_3)$ are taken modulo common
negation.

A rational basis consists of $\PP^3(\R)$, the six lunes
$t_i,t_j\ge0$ projected from $S^3$, and $\Delta$. Indeed their
chamber coefficients are $1$, $(1+\epsilon_i\epsilon_j)/2$ and
the indicator of equal signs. The constant and six pair characters
are orthogonal, and the indicator has nonzero pairing with the
remaining character $\epsilon_0\epsilon_1\epsilon_2\epsilon_3$.
Explicitly the indicator is
$\big(1+\sum_{i<j}\epsilon_i\epsilon_j+
\epsilon_0\epsilon_1\epsilon_2\epsilon_3\big)/8$.

The first seven volumes are $\pi^2$ and $\pi\theta_{ij}$, where
$\theta_{ij}$ is the angle between faces $i,j$. Indeed the sphere
covers projective space twice and a lune occupies $\theta_{ij}/(2\pi)$
of $S^3$ by rotation around its edge. Projection is one-to-one on
the interior of the lune. Divide these volumes by $\sqrt{\det H_+}$
to get their periods by (1). Rationality of $V_+/(2\pi^2)$ would
therefore make every period a rational multiple of the first.

\paragraph{Two different directions at the hyperbolic place.}
Here (1) gives a real nonzero period. Choose a complex matrix $C$
with $C^{\mathsf T}H_- C=I$, for example
$C=B^{-1}\operatorname{diag}(i,1,1,1)$. On the unit $S^3$,
$q(Cu)=1$ and the pullback of $\Omega$ is $\det C$ times the sphere
volume form. The closed cycle $u\mapsto[Cu]$ thus has period
$2\pi^2\det C$, purely imaginary and
nonzero since $(\det C)^2=1/\det H_-<0$. Comparison therefore rules
out $V_+/(2\pi^2)\in\Q$, giving the claimed counterexample.
\hfill$\square$

\newpage
\section{Comparison for one form}
We specialize OpenAI's comparison theorem~\cite{O}. We give
the matrix argument to isolate the precise assertion used.

Choose a basis of relative algebraic de Rham cohomology over the
number field with the given form first. Its class is nonzero by
the hypothesis on periods. At each embedding choose any rational
basis of relative cycles and the dual Betti cohomology basis.
Write $I_+,I_-$ for the period matrices
(rows are cycles, columns are forms), and set $P_\pm=I_\pm^{-1}$.
Thus $P_\pm$ converts Betti coordinates to de Rham coordinates.
Let $e$ be the first coordinate vector. A field automorphism $\sigma$
of $\C$ extending the change of embedding exists. Put
\[
                B=P_-^{-1}\sigma(P_+),\qquad g=B^{-1}\overline B.
\]
The bar means ordinary entrywise complex conjugation.

\paragraph{The external input in matrix form.}
Every rational linear equation on the entries of $P_+$ that holds
at $P_+$ holds also at $P_+g$. Only the equations saying that one
specified rational vector maps into $\C e$ will be used.

\paragraph{Deduction.}
By hypothesis $I_+e=c v$ with $c\ne0$ and $v$ rational. Thus
$P_+v=c^{-1}e$. All entries except the first vanish, so the input
gives $P_+gv\in\C e$. Invertibility gives $gv\in\C v$, whence
\[
                  \overline{Bv}=\overline Bv=Bgv\in\C Bv .
\]
But $Bv=\sigma(c)^{-1}I_-e$. The column of conjugate periods is
therefore proportional to its complex conjugate. Dividing the column
by any nonzero entry gives a real vector, as claimed. \hfill$\square$

\paragraph{Scope of the input.}
For the pair one uses the finite diagram of $U$, the four walls, their
pairwise intersections, and their triple intersections, with alternating
restrictions. More generally include all nonempty intersections. A
point on the walls gives the augmented simplex on the walls through it,
an exact complex. Thus this diagram computes relative cohomology.
Each nonempty term is a smooth affine variety, a principal open
set in a projective linear space. The algebraic form with zero entries
on the walls is a de Rham cocycle. The usual functorial de Rham
comparison~\cite{DR} on the terms gives comparison on the total
complex by filtering by the number of walls. It pairs this cocycle
with a relative chain by integration.

This is exactly a finite cell complex in OpenAI's terminology. Use the
same de Rham basis for the two embeddings. The comparison theorem
provides a group $G_+$ of matrices with the following two properties.
\begin{enumerate}
\item Every polynomial relation over $\Qa$ at $P_+$ holds on
$P_+G_+$.
\item $B^{-1}\tau(B)\in G_+$ for every field automorphism $\tau$ of $\C$.
\end{enumerate}
Taking $\tau$ to be complex conjugation proves the stated input.
We never apply $\sigma$ to a volume and identify the result with a
volume at the other embedding.

\newpage
\section{Transcendence of the volume fraction}
The same comparison theorem gives transcendence of $V_+/(2\pi^2)$.
Use the ordered basis of cycles from Section~3. Write
\[
 I_+ e=c v,\qquad c=\pi^2/\sqrt{\det H_+},\qquad
       v=(1,(\theta_{ij}/\pi)_{i<j}, V_+/\pi^2)^{\mathsf T}.
\]
Let $w$ be the last coordinate vector. Then $P_+w$ is algebraic.
Indeed take the constant function $1$ on the triple intersection
$t_1=t_2=t_3=0$ in the relative diagram. It has total degree three.
Here is the sign calculation. Parametrize each chamber by
$t_i=\epsilon_i s_i$ on the standard ordered simplex $\sum s_i=1$,
$s_i\ge0$. Its orientation coefficient is $\lambda=\prod_i\epsilon_i$.
In the summand indexed by a set $I$ of $p$ walls put the ordered
face opposite the vertices in $I$, with coefficient
\[
                 \lambda(-1)^{\sum_{i\in I} i+p(p+1)/2}.
\]
With the ordinary boundary multiplied by $(-1)^p$ and alternating
deletion of wall labels, the terms cancel. Indeed adjoining $j$ to
$I$ changes the coefficient by $(-1)^{p+j+1}$, and the position of
$j$ among remaining vertices plus its position among the new wall
labels is $j$, counting from zero. For $I=\{1,2,3\}$ the coefficient
is $\lambda$. Thus the vertex cocycle evaluates to zero on the first
seven cycles by orthogonality and to one on $\Delta$.

Suppose $v$ algebraic. Property 1 applied to $P_+v\in\C e$ makes
$\C v$ invariant under $G_+$. This group is defined over $\Q$,
so every conjugate line $\C(v+d w)$ is also invariant.
Choose an automorphism $\rho$ fixing $\Qa$ with $\rho(c)\ne c$,
possible by transcendence of $\pi$. By the definition of $G_+$,
$J=P_+^{-1}\rho(P_+)$ belongs to it. Then
$Jw=w$ and $Jv=(c/\rho(c))v$. These distinct eigenvalues force
$d=0$ for every conjugate. Hence $v$ is rational, already ruled out.
\hfill$\square$

\paragraph{Comparison sources.}
We record the precise statements in the Lean library~\cite{O}
used in Section~4. The group $G_+$ is defined over $\Q$ as the
algebraic group generated over $\Q$ by the Hodge operators and
the matrices $P_+^{-1}\rho(P_+)$ for $\rho$ fixing $\Qa$.
\begingroup\small\raggedright
\begin{itemize}
\item
\src{MixedTate/Cell/Basic}{L7-L42}{Cell} allows finite complexes of
schemes with integral linear combinations of maps.
\src{MumfordTate/Realization/Period}{L128-L160}{period\_inv\_apply}
fixes the direction of comparison.
\src{MumfordTate/Realization/ArchTheory}{L160-L181}{hsys\_geometric}
and \src{MumfordTate/Realization/ArchMatch}{L16-L36}{hsys\_conjugate}
give the geometric system and the matching for two embeddings.
\item
In \src{MumfordTate/G/ArchTheorem}{L20-L42}{HComparisonTheorem},
use the \src{MumfordTate/G/CoreDefs}{L25-L29}{generic} clause of
\texttt{comparison} and the twist clause
of \texttt{transport}. The definitions of
\src{Groups/RSys/Defs}{L232-L265}{group}, \texttt{torsor} and
\texttt{Generic} give property 1, since the algebraic locus of $P_+$
over $\Qa$ equals $P_+G_+$. The definitions of
\src{Groups/RSys/MatchDefs}{L92-L111}{bridge} and
\texttt{Transport.twists} give property 2.
The assembled results are
\src{Proofs/GeometricPeriodFields}{L907-L912}{ArchTheory.assembled}
and \src{Proofs/GeometricPeriodFields}{L1749-L1758}{HComparisonTheorem.assembled}.
\end{itemize}
\endgroup

\newpage
\section*{Scope of the formalization}
The accompanying \href{https://github.com/sashakolpakov/raional-simplex-geometric/tree/main/Lean}{Lean files}
use the version of OpenAI's library packaged by Mares~\cite{Lean}.
The theorem \texttt{rational\_period\_multiples} applies to finite
complexes with two embeddings and a common de Rham basis. It
deduces rationality of the period line at the second embedding
from rationality at the first. This implies the real-line assertion
used here. The comparison result enters as the imported theorem
\texttt{HComparisonTheorem.assembled}.

Lean also verifies the Gram matrices, radial Jacobian, deformation
on normalized lifts modulo sign, chamber basis in sign coordinates,
and boundary signs. The theorem \texttt{irrational\_volume\_fraction}
takes the geometric period identifications as hypotheses.
For \texttt{transcendental\_volume\_fraction} we also supply
algebraicity of the de Rham coordinates of the vertex class.
The construction of the relative cycles and the identification of
the comparison pairing with these integrals and vertex values
remain written arguments.

\paragraph{Acknowledgments.}
The author used OpenAI's Codex to investigate proof strategies,
develop the geometric and arithmetic arguments, check references,
draft and revise the manuscript, and prepare the Lean files and
symbolic checks. The earlier version of this paper used a
dilogarithm calculation for the same two tetrahedra. The present
version owes the use of chambers to \cite{L} and the approach to
comparison to \cite{M}. No priority is claimed for the negative
answer to the Rational Simplex Problem.

\begingroup\small\raggedright

\endgroup
\end{document}